\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[margin=1in]{geometry}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newcommand{\G}{\mathcal{G}}
\title{A Lean verification of Heule's 510-vertex unit-distance graph}
\author{Aafi Khan Malek\\\small Independent researcher, Ahmedabad, India}
\date{1 December 2026; revised 2 December 2026}
\begin{document}
\maketitle

\begin{abstract}
We verify that the 510-vertex unit-distance graph in Heule's CNP-SAT
archive has chromatic number five. Lean checks a packed five-colouring
on all 2,504 edges and a 41,633-addition refutation of the ordered
10,529-clause four-colouring formula. The two checks compose into one
finite-graph theorem. Lean also checks that the graph's real unit
edges rule out a proper four-colouring of the plane. Both conclusions
use only the three standard Lean axioms. An earlier Lean proof that the
plane is not four-colourable used the same graph but relied on
\texttt{Lean.ofReduceBool}. Here the refutation is replayed in the
kernel, and the five-colouring is also checked.
\end{abstract}

\begin{theorem}
Let $\G$ have the 510 vertices and 2,504 edges of the pinned graph
described below. There exists a proper five-colouring of $\G$ and there
is no proper four-colouring of $\G$. Thus $\chi(\G)=5$.
\end{theorem}

In Lean the theorem is \texttt{HN.G510.chromatic\_five\_witness}. It
conjoins existence of a map from \texttt{Fin 510} to \texttt{Fin 5}
with unequal colours on every listed edge and nonexistence of such a
map to \texttt{Fin 4}. A colouring using fewer than four colours would
give a four-colouring by including its colours into \texttt{Fin 4}.

De Grey found the first unit-distance graph with chromatic number five,
with 1581 vertices \cite{degrey}. Heule reduced such graphs by clausal
proof minimisation, first to 553 and then to 529 vertices
\cite{heule18,heule19}. The 510-vertex graph verified here is archived
in his CNP-SAT repository \cite{heule}. Nesterov's HadwigerNelson
project \cite{nesterov}, announced on the Lean Zulip in July 2024,
already proves in Lean that the plane is not four-colourable. It does
so by showing that this 510-vertex graph is not four-colourable. Its
refutation step uses the \texttt{unsat\_decide} tactic built on LeanSAT.
The proof term of that tactic applies \texttt{Lean.ofReduceBool}, so it
trusts the Lean compiler. Here the refutation is replayed in the
kernel, and the final theorems depend only on \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}. A five-colouring is
also checked, which gives the exact chromatic number of the finite
graph. A separate result gives the stronger lower bound of six for the
unrestricted plane \cite{plane}. This note therefore re-verifies known
results with a smaller trusted base. It verifies the archived benchmark
and its plane obstruction, and it contains no new mathematical result.

\section{Coordinates and ordered formula}

Each coordinate in the archived input has eight integer coefficients
over 96 in the basis
\[
1,\ \sqrt{3},\ \sqrt{5},\ \sqrt{15},\ \sqrt{11},\ \sqrt{33},\ \sqrt{55},\ \sqrt{165}.
\]
The prime square classes of 3, 5 and 11 are independent over the
rationals. For a subset $a$ of the three primes write $r_a$ for its
product. Multiplication in the basis uses
$\sqrt{r_a}\sqrt{r_b}=r_{a\cap b}\sqrt{r_{a\triangle b}}$.
An exact comparison of squared distances on all $\binom{510}{2}$
pairs recovers the 2,504 archived edges and verifies all coordinates
are distinct. Lean separately proves \texttt{HN.G510.real\_edges\_unit},
the real squared-distance identity for the endpoints of every listed edge.

The Boolean variable for vertex $v$ and colour $c$ is $4v+c+1$, with
zero-based vertex and colour indices. One clause at each vertex requires
some colour. Four binary clauses at each edge forbid a common colour,
and three unit clauses fix the colours of the triangle $(0,3,4)$ to
$(0,1,2)$. A proper four-colouring can be relabelled to meet the three
units. Conversely a satisfying valuation gives a proper colouring by
selecting any available colour at each vertex. The clause count is
$510+4\cdot2504+3=10529$. The Lean bridge checks clause containment for
this ordered DIMACS input in 32 bands.

\section{Kernel checks}

Heule's CNP-SAT archive contains the coordinates and edges of this graph
but no CNF formula or proof for it. The refutation used here comes from
\texttt{calibration-510/g510-4.drat.xz} in the
\texttt{hadwiger-nelson/verification/six-chromatic-search} directory of
the replay repository. Kissat 4.0.4 at revision \texttt{8af8e56f}
produced this DRAT proof from the ordered formula in about 16 seconds.
Then \texttt{drat-trim} at revision \texttt{2e3b2dc0} trimmed it to the
LRAT trace replayed below, and \texttt{lrat-check} accepted that trace.

The refutation uses reverse unit propagation. To justify an addition,
the checker falsifies the proposed clause and follows ordered hints.
A hinted clause with one remaining literal forces that literal. A clause
with no remaining literal supplies the contradiction. The checked
sequence contains 41,633 additions and 2,302,997 hints and ends at empty
clause ID 80,607. The kernel replay has 11 input shards and 52 proof
bands. It yields \texttt{HN.G510.coreUnsat}. A separate Python replay
and external DRAT and LRAT checkers verify the pinned trace as well.
The coverage theorem and the refutation yield
\texttt{HN.G510.no\_four\_colouring\_via\_raw}.

For the upper bound, let $c_0,\ldots,c_{509}$ be the pinned witness and
store $W=\sum_{i=0}^{509}c_i8^i$ as a natural number. The colour at $i$
is computed from $(W\mathbin{\mathrm{div}}8^i)\bmod 8$. Independently
decoding all digits reproduces the original witness. Lean reduces the
colour comparisons on the edge shards, then combines the shard checks.
The packed kernel check completed in 3.49 seconds in the reported
environment. The final finite theorem composes this witness with the
refutation. Its axiom audit lists \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}.

The real embedding uses square roots constructed from the least-upper-bound
property. Restricting any proper plane colouring to these coordinates
would give a proper colouring of the graph. The audited theorem
\texttt{HN.G510.unit\_distance\_plane\_requires\_five} rules out every map
$\mathbb{R}^2\to\{0,1,2,3\}$ assigning distinct colours at unit distance.

\section{Reproduction and contributions}

The \href{https://github.com/Aafimalek/novel-discoveries/tree/7252793a0e72079b25565deefae17c5697a06c4e/hadwiger-nelson/verification/g510-lean}{pinned replay packet}
contains commands, source hashes and the axiom receipts. It uses Lean
4.36.0 at revision \texttt{611c117b} and Mathlib at revision
\texttt{fc4f59e5}. The strict builds used one worker, a 2450 MiB Lean
memory limit, and warnings treated as errors. The replay instructions
include the source and certificate inputs and the packed witness generator.
The plane composition passed in a fresh overlay with a peak resident set
of 2,383,856 KiB. Other attempts at this composition exceeded the
2450 MiB cap during the final import. In each case Lean aborted with
signal 6 and wrote no object file. The timing wrapper still prints
\texttt{exit=0} after such an abort, because GNU \texttt{time} reports
the exit code field as zero for a process killed by a signal. One of
these aborts is appended to \texttt{kernel-through80607.log}. It comes
from a composition attempt that ran after the terminal band had passed.
It is not part of the kernel replay. Each receipt in the replay journal records
the exit code of its own Lean process, and all 65 receipts record exit
code~0. A cap of 4096 MiB leaves headroom for the composition, but that
setting has not been run.

This note is AI-authored. AI systems (ChatGPT and OpenAI Codex) built
the Lean development and wrote the note. Aafi Khan Malek directed the
project and checked the results. Claude (Anthropic) made the
2 December revisions.

\end{document}